\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs,graphicx}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Rim}{\partial_{\mathrm{c}}B}
\hypersetup{pdftitle={Sharp packing bounds for Poly-5 and Handy-Octs},
 pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer},
 pdfsubject={Boundary coverage by pentominoes and convex enclosures of octiamonds},
 pdfkeywords={polyomino, polyiamond, exact cover, finite enumeration}}
\title[Sharp packing bounds for Poly-5 and Handy-Octs]{Sharp packing bounds for Poly-5 and Handy-Octs}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 19, 2026}
\thanks{The authors acknowledge assistance from OpenAI Codex in mathematical exploration,
checking, and manuscript preparation.}
\begin{document}
\begin{abstract}
On the 89-square Poly-5 board, distinct pentominoes can cover at most
26 of the 28 boundary squares and 56 of the 60 exterior unit edges.
Both maxima occur in a full tiling. For the five Handy-Octs octiamonds,
the least area of a convex triangular-grid enclosure is 43 unit triangles.
There is one optimal enclosure and it has precisely five packings, up to
lattice symmetries. We prove the bounds by finite enumeration.
\end{abstract}
\maketitle

\section{The boundary of Poly-5}
Kate Jones's Poly-5 consists of one copy of each free polyomino of orders
one through five \cite{polyset}. A free polyomino is a side-connected union
of unit squares, considered up to translation, rotation, and reflection.
There are 21 pieces. In the tray, their 89 squares fill centered rows of
widths
\[
  1,\ 1,\ 3,\ 5,\ 7,\ 9,\ 11,\ 15,\ 11,\ 9,\ 7,\ 5,\ 3,\ 1,\ 1.
\]
Kadon records boundary constructions by Sara Hopper and Doug Caine,
followed by tilings of Kate Jones and Nathan Gilbert in which smaller
pieces meet only four exterior edges \cite{perimeter}. Here we establish
the obstruction to improving that record.

\begin{theorem}\label{thm:poly}
Any disjoint packing of distinct free pentominoes on the Poly-5 tray
misses at least two boundary squares and at least four exterior unit
edges. Both bounds are attained by the pentominoes of a single full tiling.
\end{theorem}

\begin{center}
\begin{minipage}[c]{.39\linewidth}
\centering\includegraphics[width=.97\linewidth]{poly5-figure.pdf}
\end{minipage}\hfill
\begin{minipage}[c]{.55\linewidth}\small
\textbf{Figure 1.} A full tiling attaining both bounds. Each letter
labels all the squares of one piece. A and C are the only smaller pieces
on the boundary. Each contributes one boundary square with two exposed
edges. The other 19 pieces comprise the domino, the other tromino, the
five tetrominoes and the twelve pentominoes.
\end{minipage}
\end{center}

\newpage
\section{One possible missing boundary square}
\begin{proof}[Proof of Theorem~\ref{thm:poly}]
Center coordinates at the middle of the tray \(B\). Write \(\Rim\) for
its boundary squares and let \(w(s)\) count the exterior edges of square
\(s\). The four tips have weight three. Each of the other 24 boundary
squares has weight two. In particular, a packing that misses at most
three exterior edges misses at most one boundary square.

It suffices to test whether a packing can cover \(\Rim\setminus\{h\}\)
for some \(h\in\Rim\). This includes the case of covering every boundary
square, since the test imposes no condition on \(h\). The eight square
symmetries give five choices up to congruence (Table~\ref{tab:rim}).

Construct the free pentominoes by starting with one square and adding
a side-adjacent square four times. At each step identify translates and
the eight square symmetries. Every connected shape has such a growth
order, for instance along a rooted spanning tree. The successive
numbers of shapes are \(1,1,2,5,12\). For each of the twelve final shapes
generate its distinct oriented translates contained in \(B\) that meet
\(\Rim\). This gives 1,176 placements. For a fixed \(h\), keep only
placements that meet \(U_0=\Rim\setminus\{h\}\), obtaining \(\mathcal P_0\).

The following recurrence specifies the search completely. Its arguments
are the squares \(U\subseteq U_0\) still to cover and the available
placements \(\mathcal P\). Write \(P\sim Q\) if the placements intersect
anywhere on the board or have the same free shape. Set
\(F(\varnothing,\mathcal P)=1\). Otherwise choose \(s\in U\) minimizing
\(\#\{P\in\mathcal P:s\in P\}\), breaking ties by lexicographic \((x,y)\).
Set
\[
 F(U,\mathcal P)=
 \sum_{\substack{P\in\mathcal P\\s\in P}}
 F\bigl(U\setminus P,\,\{Q\in\mathcal P:Q\not\sim P\}\bigr).
\]
An empty sum is zero. Each potential packing selects exactly one placement
at the chosen square. Each branch reduces \(|U|\). Thus
\(F(U_0,\mathcal P_0)>0\) precisely when a disjoint packing of distinct
shapes covers \(U_0\). Placements covering only squares already covered or
outside \(U_0\) are never needed to establish existence.

\begin{table}[h]
\centering\small
\caption{Search for a covering with one permitted missing square.
The node count includes the root and all empty sums.}\label{tab:rim}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(h\)&Orbit size&\(|\mathcal P_0|\)&Nodes&\(F(U_0,\mathcal P_0)\)\\
\midrule
\((7,0)\)&4&1,176&944,160&0\\
\((6,0)\)&4&1,168&15,893&0\\
\((5,1)\)&8&1,148&118,978&0\\
\((4,2)\)&8&1,130&60,023&0\\
\((3,3)\)&4&1,127&26,437&0\\
\bottomrule
\end{tabular}
\end{table}
The five zeroes force at least two missing squares, each of weight at
least two. Figure~1 supplies equality in both bounds.
\end{proof}

\newpage
\section{Convex enclosures of the Handy-Octs}
The five Handy-Octs occupy eight unit triangles each. Kadon illustrates
a convex enclosure with three unused triangles and asks if one or two
suffice. It credits George Sicherman with ruling out an enclosure with
zero unused triangles \cite{handy}. An enclosure here is a convex union
of closed unit triangles of the fixed triangular lattice. We allow all
lattice rotations, reflections, and translations of each piece.

\begin{theorem}\label{thm:handy}
The least area of a convex triangular-grid enclosure of all five
Handy-Octs is 43 unit triangles. Up to lattice symmetry there is exactly
one enclosure of this area that admits a packing, and it admits exactly
five inequivalent packings.
\end{theorem}

\begin{center}
\includegraphics[width=.98\linewidth,trim=0 0 0 26,clip]{handy-solutions.pdf}

\begin{minipage}{.91\linewidth}\small
\textbf{Figure 2.} The five optimal packings. The white cells are
the three unused unit triangles in each enclosure.
\end{minipage}
\end{center}

Take axial coordinates in two unit directions at \(60^\circ\). Write
\(ij+\) for the triangle with vertices \((i,j),(i+1,j),(i,j+1)\)
and \(ij-\) for the other triangle of the same unit parallelogram.
Our labels A through E follow reading order in Kadon's five-piece
drawing. The precise inputs are
\begin{center}\small
\begin{tabular}{@{}cl@{}}\toprule
Piece&Triangles\\\midrule
A&\texttt{00+ 01+ 02+ 00- 01- 11+ 10- 20+}\\
B&\texttt{01+ 00- 01- 11+ 11- 21+ 21- 31+}\\
C&\texttt{01+ 00- 01- 10+ 11+ 11- 21+ 21-}\\
D&\texttt{01+ 01- 11+ 10- 11- 21+ 20- 21-}\\
E&\texttt{00- 01- 10+ 11+ 10- 11- 21+ 21-}\\
\bottomrule\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:handy}]
Every boundary edge of a convex grid enclosure lies in one of the three
lattice directions. Intersecting the extreme supporting half-planes,
then translating the coordinate minima to zero, gives
\[
 0\le x\le a,\qquad 0\le y\le b,\qquad
 \ell\le x+y\le a+b-h .
\]
Here \(a,b,\ell,h\) are integers. Because the four coordinate extrema
are attained, \(0\le\ell,h\le\min(a,b)\). Conversely such bounds
describe a grid enclosure whenever its area is positive. Removing the
two corner triangles from the parallelogram gives area
\[
 N=2ab-\ell^2-h^2.
\]
Every unit-width column and row strip between the extrema contains
at least one unit triangle, so \(a,b\le N\).

\newpage
For each \(40\le N\le43\), enumerate \(1\le a,b\le N\) and
\(0\le\ell\le\min(a,b)\). Keep the quadruple if
\(2ab-\ell^2-N=h^2\) for an integer \(0\le h\le\min(a,b)\).
In cyclic order the six directed sides, including zero lengths, measure
\[
 (a-\ell,\ b-h,\ h,\ a-h,\ b-\ell,\ \ell).
\]
This list determines the polygon by following the six successive
lattice directions. Cyclic shift and reversal account for all rotations
and reflections. For each equivalence class keep the lexicographically
first \((a,b,\ell,h)\).

For a representative board \(D\), form the placement set \(\mathcal P_j\)
of each piece \(j\). Apply the six powers of
\((x,y)\mapsto(-y,x+y)\), with and without reflection
\((x,y)\mapsto(x+y,-y)\), to all its triangle vertices. Translate the
minima of \(x,y\) to zero. Try integer offsets \(0\le i<a\), \(0\le
j'<b\) and keep each distinct placement whose vertices satisfy all six
board bounds. Convexity gives containment, and two placements have
disjoint interiors precisely when they share no triangular cell.

For an occupied cell set \(M\), start with \(g_0(\varnothing)=1\) and
zero for all other sets. For each piece in the order A, B, C, D, E,
add \(g_{j-1}(M)\) to \(g_j(M\cup P)\) for each \(P\in\mathcal P_j\)
disjoint from \(M\), starting each new array at zero. Each partial packing
has a unique predecessor on removing its last piece. Table~\ref{tab:counts}
sums these counts over all occupied sets and over one representative per
board class.

\begin{table}[h]
\centering\small
\caption{Packings by prefix of the piece list. The final row gives the
contribution of the unique packable area-43 board.}\label{tab:counts}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Area or board & Boards & A & AB & ABC & ABCD & ABCDE\\
\midrule
40 &8&159&1,840&7,622&1,836&0\\
41 &3&63&755&3,228&942&0\\
42 &4&66&806&3,382&1,808&0\\
43 &5&102&1,489&8,005&3,730&5\\
\((4,6,1,2)\)&1&36&535&2,887&1,468&5\\
\bottomrule
\end{tabular}
\end{table}
The pieces occupy 40 cells, so the first possible area is 40. Only
\((4,6,1,2)\) succeeds through area 43. Its side lengths are
\((3,4,2,2,5,1)\). The unique side of length five has neighbors of
different lengths, so the board has no nonidentity symmetry. The five
packings counted on it are therefore inequivalent.
\end{proof}

\smallskip\noindent\textit{Computation and disclosure.}
OpenAI Codex drafted the manuscript, wrote and ran the enumerations,
and generated the figures from the placements. The ancillary scripts
\texttt{poly5.py} and \texttt{handy\_octs.py} reproduce Tables~\ref{tab:rim}
and~\ref{tab:counts}. Separate implementations checked the results using
a boundary-weight search and scaled triangle centroids, respectively.
This work is licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\end{document}